\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,hyperref}
\definecolor{ink}{RGB}{22,48,79}\definecolor{sea}{RGB}{0,100,104}
\hypersetup{pdftitle={One-sided Fourier zeros across a rank transition},pdfauthor={Atsuo Sadahiro},pdfsubject={Harmonic analysis and sampling},colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea}
\newcommand{\sect}[1]{\clearpage{\color{ink}\sffamily\LARGE\bfseries #1\par}\medskip}
\newcommand{\sub}[1]{\par\medskip{\color{sea}\sffamily\bfseries #1\par}}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\diag}{\operatorname{diag}}\newcommand{\spn}{\operatorname{span}}
\newcommand{\dd}{\,d}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\mc}{\mathcal B}
\begin{document}
{\color{ink}\LARGE\bfseries One-sided Fourier zeros across a rank transition\par}
\medskip
{\large Atsuo Sadahiro}\quad {\small\href{https://orcid.org/0009-0007-0245-0426}{ORCID 0009-0007-0245-0426}}
\sub{Abstract}
We study when a common nonnegative spectral weight can make several shifted Fourier sample sequences vanish for all sufficiently large positive indices while keeping each sequence nonzero. For two reflected bands with coincident endpoints modulo one, we give a criterion involving real projections of a polyhedral cone. We assume that the prescribed zero rows exclude nonzero nonnegative interior amplitudes and that the remaining image has real codimension at most one. In this setting exponential decay as $n\to+\infty$ and eventual zeros on positive tails are equivalent as existence questions. A certified four-row example persists under independent perturbations. On each of three surviving rows the opposite tail necessarily fails to decay exponentially. A polynomial in the four cosines determines exactly when signed weights can extinguish all samples in both directions.
\sub{1\quad The sampling problem}
Fix $0<A<B$. An admissible $g\in C_c^\infty(\R)$ is real, nonnegative, and has support with minimum $A$ and maximum $B$. Gaps are allowed. For finitely many distinct $z_r=e^{it_r}$ put
\[
 f_r(n)=\frac{i}{2\pi}\int_{\R}\operatorname{sgn}(x)g(|x|)e^{i(t_r+2\pi n)x}\dd x,
 \qquad n\in\Z .
\]
These samples are real. Partition the rows into $E$, required to vanish identically, and $K$, required to survive, meaning that each of their sequences has a nonzero term. All rows share the same $g$.
\sub{Relation to earlier work}
The single-offset problem with fixed phase appears in \cite{p2}. Earlier examples \cite{p3} separate eventual zeros on positive tails from simultaneous bilateral exponential decay on $10p+3$ rows. Here we prescribe the zero rows and characterize feasibility under a dimension hypothesis. The main analytic issue is that the available real hyperplane can change at the identified endpoints. We solve the correction equation in coordinates where the jump has norm one. Sections 6--8 give a four-row application, distinguish forced behavior on individual rows from joint impossibility, and detail the finite certificate.
\sub{Scope}
The criterion quantifies over one real projective parameter. In the example, nine closed intervals suffice to check that entire parameter space. The weight and the cutoff index may vary with the offsets. We make no minimality claim for the number of rows.

\sub{What changes at the transition?}
In the box of Theorem 2 one row is silent on the entire lattice. The other three are nonzero sequences with a common cutoff in the positive direction. Allowing the weight to change sign introduces a different threshold for bilateral zeros.
\begin{center}
\small\renewcommand{\arraystretch}{1.35}
\begin{tabular}{lcc}
\hline
\textbf{Feasibility in the four-row box} & $\Delta=0$ & $\Delta\ne0$\\
\hline
Nonnegative weight, prescribed one-sided zeros & Yes & Yes\\
Nonnegative weight, all samples zero & No & No\\
Signed weight, all samples zero & Yes & No\\
\hline
\end{tabular}
\end{center}
\sect{2\quad A projection criterion}
Assume $b=B-A\ge2$ and $k=A+B$ are integers. In particular $2A\in\Z$. For $c=(u,w)\in\R^{2b}$ indexed from $0$ within each block, define
\[
 M_r c=i e^{it_r A}\sum_{j=0}^{b-1}(z_r^ju_j-z_r^{j-k}w_j),\quad
 C=\{c\ge0:M_E c=0\},\quad V=\spn_{\R}C.
\]
Write $L=M_K|_V$, $H=L(V)\subset\C^q$, $q=|K|\ge2$. Require that some $c\in C$ has $u_0,w_0>0$ and that $c\in C$, $u_0=w_0=0$ imply $c=0$.
\sub{Theorem 1}
If $\operatorname{codim}_{\R}H\le1$ in $\C^q$, the following are equivalent.
\begin{enumerate}
\item An admissible weight vanishes on $E$ in the sampling sense, leaves each sequence on $K$ nonzero and gives $f_r(n)=O(e^{-\gamma n})$ on $K$ as $n\to+\infty$, for some $\gamma>0$.
\item An admissible weight with the same vanishing and survival requirements gives $f_r(n)=0$ on $K$ for all sufficiently large $n$.
\item For every $(a,d)\in\R^2\setminus\{0\}$,
$(a\Re L+d\Im L)C=\R^q$.
\end{enumerate}
\sub{Necessity}
For $0<s<1$ take $u_j=g(A+j+s)$ and $w_j=g(B-j-s)$. Splitting the integral into unit cells gives
\[
 X_r(s)=M_rc(s)=e^{-it_rs}Y_r(s),\quad
 Y_r(s)=2\pi\sum_{n\in\Z}f_r(n)e^{-2\pi in(A+s)}.
\]
Thus $X_r(-s)=\overline{X_r(s)}$ and $X_r(s+1)=z_r^{-1}X_r(s)$ using the series to extend $X_r$. Under (1) it extends holomorphically to an upper strip, smoothly to its boundary. Since $c(s)\in C$, compactness on the unit sphere gives $\|c(s)\|\le C_0(u_0+w_0)$. Both edge terms are flat at zero, i.e., vanish to all orders there. Hence $X_r$ is flat there too.

If (3) fails, separate the proper closed polyhedral image cone by a nonzero real row $r$. Then $rX_K$ lies in a closed half-plane through zero on the right and its conjugate half-plane on the left. The boundary lemma of Section 3 gives $rX_K=0$. Translating by $0,\ldots,q-1$ and inverting the Vandermonde matrix of the distinct $z_j^{-1}$ forces every row in the support of $r$ to vanish identically. This contradicts survival. No codimension bound was used.

Here and below exponential decay on a tail means a bound with some strictly positive rate. The weight realizing eventual zeros need not be the original weight in (1). Indeed, the converse construction below uses only $C$ and $L$.
\sect{3\quad Constructing the local boundary values}
\sub{Boundary lemma}
We recall the argument of \cite[Section 2]{p3}. See also \cite{br} for related boundary sign conditions. Let $G$ be holomorphic in an upper half-disc, smooth up to the diameter and flat at zero. Suppose its values on either side lie in closed half-planes through zero. Choose rotations $e^{-i\alpha_\pm}$ into the closed upper half-plane. Then
$J(w)=G(w)e^{-i\alpha_+}w^{-(\alpha_--\alpha_+)/\pi}$, with $0<\arg w<\pi$, is still flat. Integrating $J(w)w^{-2N}$ around an upper half-annulus and shrinking its inner radius gives
\[
 0\le\int_{-a}^a\Im J(s)|s|^{-2N}\dd s
 \le\pi a^{1-2N}\max_{|w|=a,\ \Im w\ge0}|J(w)|.
\]
Positivity anywhere in $0<|s|<a/2$ contradicts this as $N\to\infty$. Schwarz reflection and flatness now give $G=0$.
\sub{Proof of (3) to (2)}
Call an input positive if it belongs to $C$ and is strictly positive in every coordinate that occurs in $C$. These are exactly the relative interior points. All other coordinates vanish on $V$. Each projection in (3) is onto on $V$ and has a positive kernel vector. Indeed add to any positive vector an element of $C$ realizing the opposite projection. Conversely these two properties imply (3) by adding a sufficiently large multiple of the kernel vector.
 
First suppose $H=\{y:\Re(\ell y)=0\}$ for a complex row $\ell$. Its real and imaginary parts are independent by (3). Choose real invertible $R$ with $z=Ry$ and $\ell y=z_1+i z_2$. Here $t$ as a superscript denotes transpose. For each phase $\theta$ use $(a,d)=(-\sin\theta,\cos\theta)$ to find a positive preimage under $L$ of
\[
 e^{i\theta}R^{-1}v,\qquad v\in\R^q,\quad
 v_1+i v_2=i e^{-i\theta}u,\quad (v_3,\ldots,v_q)=h
\]
with real $u,h$ (omit $h$ for $q=2$). At some phase $\theta_*$ choose this output with every component nonzero. Indeed $\Re(e^{i\theta}\ell)$ is parallel to a coordinate axis only for finitely many phases modulo $2\pi$. Otherwise the real slice in the original coordinates lies in no coordinate hyperplane, and points with positive preimages are relatively open there.

Fix a real right inverse $U:H\to V$ of $L$. Holding $u,h$ locally constant, lift small output changes by $U$. Patch the resulting choices by a smooth partition of unity, retaining the selected choice near $\theta_*$. Approximate $u,h$ uniformly by real trigonometric polynomials and lift the difference by $U$. Compactness preserves a uniform positive margin in the active coordinates and nonvanishing at $\theta_*$.
\sect{4\quad Matching both sides of the seam}
For small $\epsilon>0$ set $\alpha=\epsilon\pi^2/2$ and define entire functions
\[
 j(\zeta)=i e^{-i(\zeta+i\alpha)}u(\zeta+i\alpha),\quad
 j^*(\zeta)=\overline{j(\bar\zeta)},\quad
 v_\epsilon=\left(\frac{j+j^*}{2},\frac{j-j^*}{2i},h\right)^t .
\]
In the upper half-plane let $l=\log(-is)$ on the principal branch and put
$G(s)=e^{-\epsilon l^2}R^{-1}v_\epsilon(\epsilon\pi l)$.
For real $s>0$ set $\theta=\epsilon\pi\log s$ and $\delta(s)=e^{-\epsilon\log^2s+\epsilon\pi^2/4}$. Then
\[
 G(s)/\delta(s)=e^{i\theta}R^{-1}v_\epsilon(\theta-i\alpha),
 \qquad \ell G(s)/\delta(s)=i u(\theta).
\]
The shift enforces the constraint exactly. The first expression converges uniformly in phase to the selected polynomial slice as $\epsilon\downarrow0$. Fix $\epsilon$ small and lift the difference by $U$, obtaining smooth periodic positive preimages $c_*(\theta)$, with the output still nonzero in every component at $\theta_*$. The phase formula follows from $l=\log s-i\pi/2$ on the right. We have $G(-s)=\overline{G(s)}$ on the real axis. Bounded imaginary part of $l$ and the Gaussian in $\Re l$ give flatness even after differentiation of any order.

For $H=\C^q$ take $R=I$ and all components of $v$ free. The same selection works in the whole real slice. Take $v_\epsilon=v$ after polynomial approximation, with no constraint to enforce.

Write $D_s=\diag(e^{it_rs})_{r\in K}$ and $Z=D_1$. The involution
$c^\#=(\rev w,\rev u)$ reverses each block and exchanges them. We have $M_rc^\#=z_r^{-1}\overline{M_rc}$, so $V,C$ are invariant and $ZH=\bar H$. On $(0,1)$ choose a smooth positive seed $c_0$ equal to $\delta(s)c_*(\theta)$ near $0+$ and satisfying $c_0(1-s)=c_0(s)^\#$. Interpolate by convex combinations with a positive invariant constant in the middle. Then $Y_0=D_sLc_0$, extended periodically, agrees locally on both sides of zero with $D_sG(s)$.
\sub{A matrix weight}
Set $w=e^{2\pi i s}$, using $s=\log w/(2\pi i)$ near $w=1$. In the hyperplane case define $T^{-1}y=(\ell y,\bar\ell y,z_3,\ldots,z_q)^t$ with $z=Ry$, and otherwise take $T=I$. Put
\[
 \phi_+=e^{-s^{-1/4}},\quad \phi_-=e^{-(-s)^{-1/4}},\qquad
 \mc_0=D_sT\diag(\phi_+,\phi_-,\phi_+,\ldots,\phi_+).
\]
Use arguments $(0,\pi)$ for $s$ and $(-\pi,0)$ for $-s$. The diagonal has $q$ entries, with $\phi_-$ only in position two. Both factors are flat on both sides, and each is real positive on its designated side.

\sect{5\quad Removing the unwanted modes}
Let $\eta=\exp(-(1-w)^{-1/2})$ on the disc. It remains flat at 1 after multiplication by any fixed product of inverse $\phi_\pm$, since $\Re(1-w)^{-1/2}\ge |1-w|^{-1/2}/\sqrt2$. Choose smooth circle data $\mc,J$ with only finitely many negative powers, $\mc$ invertible off 1 on the circle, and locally
\[
 \mc=\mc_0+\eta U_1,\qquad J=D_sG+\eta U_2
\]
with smooth errors $U_i$. Indeed, cut off each germ near 1. Divide its $\bar\partial$ derivative by $\eta$, extend smoothly with compact support to the plane (it vanishes near 1), and convolve with $1/(\pi w)$. Subtract $\eta$ times this solution from the cutoff germ to obtain holomorphic disc data. For the matrix, connect the two ends away from 1 by a smooth invertible target agreeing with the germ near 1, using path connectedness of $\mathrm{GL}_q(\C)$. Divide the difference between the target and the disc data by $\eta$ and approximate the quotient uniformly by a Laurent polynomial. Add $\eta$ times that polynomial to the disc data. This ensures invertibility since $\eta$ times the target inverse is bounded. Now $F=\mc^{-1}(Y_0-J)$ extends smoothly and flatly at 1 by factoring out $\mc_0$ locally.
\sub{The jump and the contraction}
In Sections 5--6, $X$ denotes a correction variable, distinct from the functions $X_r$ in Section 2. Seek $Y=Y_0+\mc(X+S\bar X)$. Take $S=0$ in full dimension. Otherwise for $0<s<1$ let
\[
 m=\ell D_s^{-1}\mc,\qquad S=-\bar m^t\bar m/(m\bar m^t).
\]
Since $mS=-\bar m$, the correction after applying $D_s^{-1}$ belongs to $H$. On the right $m/\phi_+$ equals the first unit row up to flat error. On the left write $s=1+r$. The row $\ell Z^{-1}$ is a nonzero real multiple of $\bar\ell$ since their real functionals have kernel $ZH=\bar H$. Thus $m/\phi_-(r)$ equals a real nonzero multiple of the second unit row up to flat error. The one-sided limits of $S$ are $-E_{11},-E_{22}$, the negatives of coordinate projections. All one-sided derivatives are bounded.

Let $P_n$ project onto $w^{-j}$ for $j\ge n>0$. With $X=P_nX$ solve
\[
 X+P_n(S\bar X)=-P_nF
\]
in $L^2$. For $D_*=S(0+)-S(1-)$ the symbol $S-D_*(1/2-s)$ is continuous on the circle. Approximate it uniformly within $1/4$ by a trigonometric polynomial. Once its degree is below $2n$, its product with $\bar X$ projects to zero. The remaining sawtooth has norm at most $1/2$ since $\|D_*\|\le1$. Real-linear contraction gives $\|X\|_2\le4\|P_nF\|_2=O_M(n^{-M})$ for every $M$.

\sect{6\quad Positivity and the four-row example}
Since $P_n\bar X=0$, the product projection is a commutator applied to $\bar X$, with kernel
\[
 e^{-2\pi in(s-t)}\frac{S(t)-S(s)}{1-e^{-2\pi i(s-t)}}.
\]
This follows by Abel regularization of the geometric series. On compact interior arcs the difference cancels the diagonal singularity uniformly before taking the limit. Differentiate the limiting divided difference. At circle distance below $r/2$, $r=\min(s,1-s)$, both arguments lie on the same smooth branch. Elsewhere the denominator is bounded below by a constant times $r$. Thus the $j$th derivative in $s$ is bounded by $C_j(1+n)^jr^{-j-1}$. Cauchy--Schwarz and smooth rapid decay of $P_nF$ give an interior representative with
$|X^{(j)}(s)|\le C_{j,M}n^{-M}r^{-j-1}$.
 
All derivatives of $\mc$ decay like $O_j(e^{-c r^{-1/4}})$ for some $c>0$. Hence
$c_1=c_0+UD_s^{-1}\mc(X+S\bar X)$
is flat at both ends, and the correction divided by $\delta(r)$ tends uniformly to zero as $n$ grows. Positivity follows from the seed margins near the ends and on the compact middle. Also $Y=J+\mc(F+X+S\bar X)$ has only finitely many negative powers.

Average $c_1(s)$ with $c_1(1-s)^\#$. This averages $Y(s)$ with $\overline{Y(1-s)}$, taking real parts of coefficients without reversing indices. Use the first block for $g(A+j+s)$ and set $g$ to zero at the joins and outside. Flatness gives smoothness, reflection gives the required second block, and positivity of the two starting coordinates preserves both edges. Along $s_j=\exp((\theta_*-2\pi j)/(\epsilon\pi))$ the averaged output divided by $\delta(s_j)$ has the same nonzero components in the limit as the seed, since the correction is $o(\delta)$ even for fixed large $n$. Thus every row of $K$ survives, while the averaged inputs still belong to $V$ and annihilate $E$. Section 2 gives (2), which implies (1). \hfill$\square$
\sub{Theorem 2}
Take $A=3/2$, $B=11/2$. Let $x_r^0$ be the roots of
\[
 P(x)=4800x^4+1600x^3-3604x^2-400x+301
\]
in $(.26,.27),(-.96,-.95),(-.36,-.35),(.71,.72)$ respectively, indexed from zero. Independently choose $|x_r-x_r^0|\le10^{-7}$ and put $t_r=\sigma_r\arccos x_r$ with $\sigma=(1,1,-1,-1)$. For each choice there are an admissible weight and an integer $N$ with $f_0\equiv0$ and $f_r(n)=0$ for $r=1,2,3$ and $n\ge N$. For \emph{every} admissible weight with $f_0\equiv0$ and exponential decay as $n\to+\infty$ on the other three, each such row satisfies, for $a_m=(-1)^mf_r(-m)$,
\[
 \limsup_{m\to\infty}\max(\pm a_m,0)^{1/m}=1\quad\text{for both signs}.
\]
\sect{7\quad The rank transition}
For the box of Theorem 2 define $S_r=(\sin((2+j)t_r))_{j=0}^3$ and $T_r=(\cos((2+j)t_r))_{j=0}^3$. Then
\[
 e^{it_r/2}M_rc=-S_r(u+\rev w)+iT_r(u-\rev w).
\]
Section 8 certifies that $T$ is invertible, each triple of sine rows has a one-dimensional kernel generated by a mixed-sign vector with no zero entries, and the interior and projection conditions of Theorem 1 hold for $E=\{0\}$. Thus the full real rank is 7 or 8. Row zero gives two independent constraints and its kernel contains a strictly positive input. Hence $\dim_{\R} H$ is 5 or 6. Theorem 1 gives existence.

For any weight under the decay hypothesis of Theorem 2, suppose another row $j$ vanishes identically. Then $v=u+\rev w\ge0$ lies in the common kernel of $S_0,S_j$. On its nonzero nonnegative part each remaining $S_h v$ has constant strict sign by convexity and the corresponding triple test. Thus $X_h$ of Section 2 lies in a closed half-plane on the right and the conjugate one on the left. Flatness and the boundary lemma force zero, contradicting the triple test wherever $v\ne0$. Exponential decay on the negative tail on even one remaining row would make its flat $Y_h$ analytic and hence zero.

For $d_n=(-1)^nf_h(n)$ the even derivatives of $Y_h$ at zero give
$\sum_n n^{2j}d_n^+=\sum_n n^{2j}d_n^-$ for every $j\ge0$, with $d^\pm=\max(\pm d,0)$. If either part decayed exponentially on the negative tail, its sum weighted by $\cosh(\tau n)$ would be finite for small $\tau>0$. Summing the moment equalities by nonnegativity gives the same for the other part, a contradiction. Boundedness proves Theorem 2.
\sub{Theorem 3}
Even without prescribing row zero, simultaneous bilateral exponential decay is impossible for admissible weights. For real signed weights retaining both edges it is equivalent to exact simultaneous annihilation as an existence question. Both are possible precisely when
\[
 \Delta=1+2\sum_{i<j}x_ix_j+8\prod_i x_i=0.
\]
Indeed $S_r/\sin t_r$ evaluates the Chebyshev polynomials $U_1,\ldots,U_4$ of the second kind. The coefficient of $U_0$ in $\prod_i(x-x_i)$ is $\Delta/8$ by expansion. Thus $S$ is singular exactly on this surface. On this surface a generator $p$ of its kernel yields signed annihilation by taking $g(A+j+s)=p_j\exp[-1/(s(1-s))]$ inside each cell, zero elsewhere. Its two outer coefficients are nonzero. At the center $p=(200,-1,200,300)$ since $\sum_j p_jU_{j+1}=P$. Moving any single cosine alone off its center makes $S$ invertible, as the other three still have kernel $\R p$.
\sect{8\quad Bilateral obstruction and certificate}
Under bilateral exponential decay all $X_r$ are real analytic on the real axis. At rank 8 a fixed real inverse recovers $c(s)$ analytically through zero. Flatness of $u_0$ forces it to vanish throughout the first cell, contradicting the support minimum even for signed weights.

At rank 7 take a real dependence $\sum\lambda_r S_r=0$. Every coefficient is nonzero by triple independence. Then $\Re\sum\lambda_r e^{it_r/2}X_r(s)=0$ first on $(0,1)$ and hence on the whole line. Translate by $0,\ldots,7$ and expand the real part. The eight nodes $z_r,z_r^{-1}$ are distinct, so Vandermonde inversion forces all $X_r=0$. For nonnegative inputs this contradicts the mixed signs in the triple kernels. This proves Theorem 3.
\sub{Finite verification for Theorems 2 and 3}
The appendix gives the full certificate. The companion directory \texttt{anc/} contains the certificate and two interval evaluations. Run \texttt{python3 run.py} there. Root isolation uses opposite endpoint signs in the four stated intervals and bisection. Enlarge each enclosure on both sides by $10^{-7}$ before evaluating the rows. Divide each $M_r$ by $\cos(t_r/2)>0$. The real part of row zero is strictly positive on all six interior columns. For $T$ and the sine triples use first- and second-kind polynomials, testing the determinant and the four alternating minors of each triple.

Stack the two real equations of row zero above the three projected rows of (3). Use directions $(1,v),(v,1)$ for $-1\le v\le1$. For any six columns the alternating five-column minors, starting with a plus and extended by zero, give a kernel vector. Each line of \texttt{cover.log} specifies the chart (starting at zero), depth $d$, index $j$ and a signed sum of these vectors by zero-based column digits. On $[-1+2j/2^d,-1+2(j+1)/2^d]$ each component has degree at most three. Its four cubic Bernstein coefficients are averages over endpoint choices for the three variable rows grouped by the number of right endpoints, by multilinearity.

All $9\cdot8\cdot4=288$ lower bounds exceed $0.056$ in \texttt{box.py}. The endpoint derivative evaluation in \texttt{cross.py} gives bounds above $0.049$. Both use outward integer intervals. A positive sum vector implies rank five since some minor is nonzero. The kernel and surjectivity tests of Section 3 follow. These bounds concern the certificate alone.
\begingroup\small
\renewcommand{\refname}{References}

\endgroup
\sect{Appendix\quad Reproducing the certificate}
\sub{A.1\quad Signed column sets}
This is the complete input to the interval tests in Section 8. A word such as
$-012467$ subtracts the kernel vector on columns $0,1,2,4,6,7$. Within each vector use the sign $(-1)^i$ when deleting column number $i$ in the ordered list, counting from zero. The three leading integers are the chart, depth and index.
\begin{center}
\begin{minipage}{0.91\linewidth}
\small
\begin{verbatim}
0 2 0 -012467 +013457 +014567 +023457 +023467
0 2 1 +012347 +013467 -023457 +034567
0 1 1 -013457 -023457 +034567
1 1 0 +012467 -013457 -014567 -023457 -023467
1 2 2 +012347 -023457 -023467
1 4 12 -023457 -023467 -123457 -123467
1 5 26 -023457 -123457 -234567
1 5 27 -013457 -023457 +034567
1 3 7 -013457 -023457 +034567
\end{verbatim}
\end{minipage}
\end{center}
\sub{A.2\quad Independent evaluation}
For $x=\cos t$ use $y=\sigma\sqrt{(1-x)/(1+x)}$ and compute
$C_j+iD_j=(1+iy)(x+i(1+x)y)^j$. The normalized row has real entries $-D_j$ for $j=1,2,3,4,5,4,3,2$ in that order. Its imaginary entries are $C_1,\ldots,C_4,-C_5,\ldots,-C_2$. Alternatively start with $C_0=1$, $D_0=y$, $C_1=2x-1$, $D_1=(2x+1)y$ and use $V_{j+1}=2xV_j-V_{j-1}$ for both sequences.

For a component $p$ of a signed sum on an interval rescaled to $[0,1]$, the Bernstein coefficients are
\[
 p(0),\quad p(0)+p'(0)/3,\quad p(1)-p'(1)/3,\quad p(1).
\]
Compute each derivative by replacing one variable row at a time by its slope on the rescaled interval and summing the determinants. The endpoint mixing and derivative implementations use integer enclosures in units of $10^{-42}$ and $10^{-32}$ respectively. The inequalities are strict for the whole box.
\sub{A.3\quad Checking the transition polynomial}
With $U_j$ as in Section 7, one also has
\[
 \det[U_j(x_i)]_{0\le i\le3,\ 1\le j\le4}
 =128\,\Delta\prod_{i<j}(x_j-x_i).
\]
Indeed append the monic polynomial $\prod_i(x-x_i)$ to $U_1,\ldots,U_4$ as a fifth column in the monomial coefficient matrix. Its determinant is $2^{10}\Delta/8$ by expansion in the Chebyshev basis. Applying the four evaluation rows followed by the leading-coefficient functional multiplies this by the Vandermonde determinant. As a cross-check, both sides have degree at most four in each variable, so equality on $\{-2,-1,0,1,2\}^4$ suffices.
\sub{Provenance}
OpenAI ChatGPT generated the mathematical arguments, manuscript and verification scripts. The computational checks address finite certificates. They do not formally verify the analytic proof.
\end{document}